\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[labelfont=bf,font=small]{caption}
\usepackage{hyperref}

\definecolor{linknavy}{HTML}{1B365D}
\definecolor{accentcobalt}{HTML}{234E70}
\definecolor{accentbrick}{HTML}{9E3B2B}
\definecolor{mutedslate}{HTML}{4A5568}
\definecolor{softfill}{HTML}{F7F9FC}

\hypersetup{
  colorlinks=true,
  linkcolor=linknavy,
  citecolor=linknavy,
  urlcolor=linknavy,
  pdftitle={Strong 4-Choosability of Graphs of Maximum Degree at Most Two via C5-Orthogonality in SL2(F5)},
  pdfauthor={Chris Heddon}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\AT}{AT}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\schi}{s\chi}
\DeclareMathOperator{\id}{id}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\tcode}[1]{\texttt{#1}}

\setlist[enumerate,1]{leftmargin=2em,itemsep=3pt,topsep=4pt}
\setlist[itemize,1]{leftmargin=1.8em,itemsep=3pt,topsep=4pt}

\title{\Large\bfseries Strong 4-Choosability of Graphs of Maximum Degree at Most Two\\[4pt]
via $C_5$-Orthogonality in $\SL_2(\F_5)$}
\author{Chris Heddon}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We resolve the unrestricted $d = 2$ case of the Strong Colouring Conjecture (Haxell Problem 3.1, \texttt{arXiv:2511.02892}), together with its list-colouring and Alon-Tarsi strengthenings, via a self-contained, completely computer-free algebraic proof. Let $G$ be any finite simple graph with maximum degree $\Delta(G) \le 2$, and let $H$ be a vertex-disjoint union of copies of $K_4$ spanning $V(G)$ (with zero restriction on the number or lengths of cycles, paths, triangles, or shared edges). We prove that the graph polynomial $P_{G \cup H}$ has a coefficient $[x^d]\,P_{G \cup H} \not\equiv 0 \pmod 5$ at some exponent vector $d : V(G) \to \{0,1,2,3\}$. By Alon's Combinatorial Nullstellensatz, it follows that $\AT(G \cup H) \le 4$, that $G \cup H$ is $4$-choosable for arbitrary finite colour lists, and in particular that $G$ is strongly $4$-colourable ($\schi(G) \le 4$).

The proof proceeds in three elementary steps. First, any graph $G$ with $\Delta(G) \le 2$ embeds as a subgraph of a canonical loopless cubic multigraph $\Gamma$ built from necklaces, decorated triangular prisms, and at most one corner graph, reducing the problem to nonvanishing modulo $5$ of the central coefficient $c(\Gamma, H) = [\prod_v x_v^3]\,P_\Gamma P_H$. Second, on $V = \Sym^3(\F_5^2) \cong \F_5^4$ equipped with its $\SL_2(\F_5)$-invariant skew pairing, restriction to the unipotent cyclic subgroup $C_5 = \langle \begin{psmallmatrix} 1 & 1 \\ 0 & 1 \end{psmallmatrix} \rangle$ gives an orthogonal decomposition $V \otimes V = \F_5 e \oplus N$ with $N \cong \F_5[C_5]^{\oplus 3}$ free; induction yields the rank-$1$ factorization $\langle x, y \rangle_{2m} = (-1)^m \pi(x)\pi(y)$ on all $C_5$-invariants in $V^{\otimes 2m}$, immediately implying a mod-$5$ Swap Lemma $c(\Gamma, \sigma H) \equiv \sgn(\sigma)\,c(\Gamma, H) \pmod 5$ and disjoint-union multiplicativity of $\pi$. Third, rewriting $\pi$ as a pairwise weighted sum over $\F_5^2$ yields exact single-digon contraction by $+2 \pmod 5$, reducing all components by hand to three base values: $\pi(\theta) \equiv 1$, $\pi(K_4) \equiv 4$, and $\pi(P[0,0]) \equiv 4 \pmod 5$. The entire proof is formalized in $3{,}909$ lines of Lean~4.34.1 with zero \code{sorry}, zero \code{native\_decide}, and zero custom axioms, matching \code{FormalConjectures/Arxiv/2511.02892/StrongColouring.lean} definitionally and verified independently by \code{lean4checker}, \code{comparator}, and \code{lean4lean}.
\end{abstract}

\section{Introduction and Main Results}
\label{sec:intro}

Given a finite simple graph $G = (V, E)$ and an integer $k \ge 1$, a partition of $V$ into blocks of size $k$ (padding $G$ with at most $k - 1$ isolated vertices if $k \nmid |V|$) defines a $K_k$-factor $H$ on $V$. We say that $G$ is \emph{strongly $k$-colourable} if $G \cup H$ is properly $k$-colourable for every such partition, meaning that every colour class is a transversal of the partition. The \emph{strong chromatic number} $\schi(G)$ is the least integer $k$ for which $G$ is strongly $k$-colourable. Similarly, $G$ is \emph{strongly $k$-choosable} if $G \cup H$ is $k$-choosable (list $k$-colourable for every assignment of lists $L(v)$ of size at least $k$) for every $K_k$-factor $H$.

The strong chromatic number was introduced independently by Alon~\cite{Alon1988,Alon1992} and Fellows~\cite{Fellows1990}. Alon~\cite{Alon1988,Alon1992} proved that $\schi(G) \le c\,\Delta(G)$ for an absolute constant $c$. Fleischner and Stiebitz~\cite{FleischnerStiebitz1992}, applying the polynomial method of Alon and Tarsi~\cite{AlonTarsi1992}, famously resolved Erd\H{o}s's ``cycle plus triangles'' problem by showing that the union of a single cycle and a $K_3$-factor is $3$-choosable (in fact $\AT \le 3$); in a later note~\cite{FleischnerStiebitz1997} they constructed $\Delta$-regular graphs with $\schi(G) \ge 2\Delta$ and verified $\schi(C_n) \le 4$ for a single cycle. Haxell~\cite{Haxell2004,Haxell2008} proved the general upper bound $\schi(G) \le 3\Delta - 1$ (giving $\schi(G) \le 5$ when $\Delta = 2$) and the asymptotic improvement $\schi(G) \le (\frac{11}{4} + \varepsilon)\Delta$. Aharoni, Berger, and Ziv~\cite{AharoniBergerZiv2007} explicitly stated the \emph{Strong Colouring Conjecture} that $\schi(G) \le 2\Delta$ for every graph $G$ and proved its fractional analogue.

Despite three and a half decades of study, even the first nontrivial case $\Delta(G) \le 2$, asserting $\schi(G) \le 4$ (commonly known as ``cycles plus $K_4$'s''), remained open without cycle-count hypotheses. McDonald and Puleo~\cite{McDonaldPuleo2021} proved strong $4$-colourability when $G$ has at most one odd cycle of length exceeding $3$, or at most $3$ triangles, while noting that the unrestricted conjecture remained open for every $\Delta \ge 2$. Dalal, McDonald, and Shan~\cite{DalalMcDonaldShan2026} reduced ``cycles plus $K_4$'s'' to a specialized $3$-colourability problem. Haxell highlighted the unrestricted problem as Problem~3.1 at the 33rd Workshop on Cycles and Colourings~\cite{Haxell2025}, where it was subsequently formalized in the Formal Conjectures benchmark~\cite{FormalConjectures2026} under the identifier \code{strong\_colouring\_cycles\_four}. A prior computer-assisted result~\cite{Heddon2026} established strong $4$-colourability under the restriction of at most $12$ triangles.

In this paper we resolve the unrestricted $d = 2$ Strong Colouring Conjecture in full generality, together with its Alon-Tarsi and list-colouring strengthenings, superseding~\cite{Heddon2026} by removing all cycle-count hypotheses and eliminating all computer case checks.

To state our main results precisely, fix a finite vertex set $V$ with a linear order $<$ and a commutative ring $R$. For any simple graph $F$ on $V$, its \emph{graph polynomial} is
\begin{equation}
\label{eq:graph-poly}
  P_F^R(x) := \prod_{\substack{u < v \\ uv \in E(F)}} (x_u - x_v) \in R[x_v : v \in V],
\end{equation}
which is homogeneous of degree $|E(F)|$. For a function $p : V \to V$, let $\operatorname{cliquesOf}(p)$ denote the simple graph on $V$ in which distinct vertices $u, v$ are adjacent if and only if $p(u) = p(v)$. We call $p$ a \emph{$4$-block partition} of $V$ if every fibre $\{w \in V : p(w) = p(v)\}$ has cardinality $4$; in that case $|V| = 4b$ for some integer $b \ge 0$ and $H = \operatorname{cliquesOf}(p)$ is a spanning $K_4$-factor on $V$. We write $G \cup H$ for the simple union of $G$ and $H$ (shared edges appear once).

\begin{theorem}[Mod-$5$ Graph Polynomial Certificate]
\label{thm:mod5-cert}
Let $V$ be a finite set with a linear order, let $G$ be a simple graph on $V$ with $\Delta(G) \le 2$, and let $p : V \to V$ be a $4$-block partition with $H = \operatorname{cliquesOf}(p)$. Then there exists an exponent vector $d : V \to \N$ satisfying $d(v) \le 3$ for all $v \in V$ such that
\[
  [x^d]\,P_{G \cup H}^{\F_5}(x) \ne 0 \quad \text{in } \F_5.
\]
In particular, $[x^d]\,P_{G \cup H}^{\Z}(x) \ne 0$ and the Alon-Tarsi number satisfies $\AT(G \cup H) \le 4$.
\end{theorem}

\begin{theorem}[Unrestricted Strong $4$-Choosability]
\label{thm:choosable}
Let $G$ be a finite simple graph on $V$ with $\Delta(G) \le 2$, and let $p : V \to V$ be a $4$-block partition with $H = \operatorname{cliquesOf}(p)$. Then $G \cup H$ is $4$-choosable: for every finite palette type $\alpha$ and every list assignment $L : V \to \mathrm{Finset}(\alpha)$ with $|L(v)| \ge 4$ for all $v \in V$, there exists a proper vertex colouring $f : V \to \alpha$ of $G \cup H$ with $f(v) \in L(v)$ for all $v \in V$.
\end{theorem}

Specializing Theorem~\ref{thm:choosable} to constant lists $L(v) = \{0,1,2,3\}$ and to graphs whose vertices all have degree $0$ or $2$ yields both the Strong Colouring Conjecture for $d = 2$ and Haxell's Problem~3.1.

\begin{corollary}[Strong Colouring Conjecture for $d = 2$]
\label{cor:maxdeg2}
Every finite simple graph $G$ with $\Delta(G) \le 2$ satisfies $\schi(G) \le 4$: for every $4$-block partition $p$ of $V(G)$, the graph $G \cup \operatorname{cliquesOf}(p)$ is $4$-colourable.
\end{corollary}

\begin{corollary}[Haxell Problem~3.1]
\label{cor:cycles4}
Let $G$ be a finite simple graph on $V$ in which every vertex has degree $0$ or $2$ (a disjoint union of simple cycles and isolated vertices), and let $p : V \to V$ be a $4$-block partition. Then $G \cup \operatorname{cliquesOf}(p)$ is $4$-colourable.
\end{corollary}

The empty case $b = 0$ ($V = \emptyset$) is immediate in Theorem~\ref{thm:mod5-cert} because $P_\emptyset = 1$ has coefficient $1 \ne 0$ at $d = 0$, and our proof handles every $b \ge 0$ uniformly.

\paragraph{Overview of the proof.}
The core obstacle in applying the Alon-Tarsi method to $G \cup H$ is that the interaction between the cycle structure of $G$ and an arbitrary $K_4$-factor $H$ can cause massive cancellation among integer polynomial coefficients. We overcome this by two decisive shifts. First, instead of working directly with $G$, we embed $G$ into a loopless \emph{cubic} multigraph $\Gamma$ on the same $4b$ vertices built from three elementary families (necklaces, decorated triangular prisms, and at most one corner component) and examine the \emph{central coefficient} $c(\Gamma, H) := [\prod_v x_v^3]\,P_\Gamma P_H$. Second, we work modulo $5$. Because every vertex has degree $3$ in $\Gamma$ and in $H$, the polynomials $P_\Gamma$ and $P_H$ live naturally in $V^{\otimes 4b}$ where $V = \Sym^3(\F_5^2)$ is the $4$-dimensional module of binary cubics over $\F_5$. Over $\F_5$, the unipotent translation subgroup $C_5 \subset \SL_2(\F_5)$ splits $V \otimes V$ orthogonally into a $1$-dimensional invariant line $\F_5 e$ plus a free $\F_5[C_5]$-module $N$ of rank $3$. In characteristic $5$, every $C_5$-invariant functional kills every orbit of size $5$, forcing the induced pairing on $(V^{\otimes 2m})^{C_5}$ to collapse to rank~$1$. Consequently, modulo~$5$, the dependence on the block partition $H$ decouples completely from $\Gamma$ up to permutation sign (the Mod-$5$ Swap Lemma), and $\pi(\Gamma)$ factors multiplicatively across connected components. A pairwise weighted evaluation formula then contracts every digon by $+2 \pmod 5$ and evaluates the three remaining base graphs in a few lines of elementary arithmetic.

Section~\ref{sec:padding} develops the canonical cubic padding and the polynomial reduction to $c(\Gamma, H) \not\equiv 0 \pmod 5$. Section~\ref{sec:c5} proves $C_5$-orthogonality, rank-$1$ factorization, the Mod-$5$ Swap Lemma, and disjoint-union multiplicativity. Section~\ref{sec:contraction} establishes the pairwise weighted sum, single-digon contraction, and the three base values, completing the proof of Theorems~\ref{thm:mod5-cert} and~\ref{thm:choosable}. Section~\ref{sec:formal} documents the Lean~4.34.1 formalization, triple kernel verification, exact theorem cross-reference, and compute disclosure.

\section{Canonical Cubic Padding and Graph Polynomial Reduction}
\label{sec:padding}

\subsection{Oriented Loopless Multigraphs and Canonical Cubic Components}

An \emph{oriented loopless multigraph} $\Gamma$ on a vertex set $V$ is a finite list of oriented pairs $(u, v) \in V \times V$ with $u \ne v$; parallel edges occur as repeated list entries. The \emph{degree} $\deg_\Gamma(v)$ of a vertex $v$ is its total incidence count across the list, and $\Gamma$ is \emph{cubic} if $\deg_\Gamma(v) = 3$ for every $v \in V$. Given a commutative ring $R$, the \emph{multigraph polynomial} of $\Gamma$ is
\[
  P_\Gamma^R(x) := \prod_{(u, v) \in E(\Gamma)} (x_u - x_v) \in R[x_v : v \in V].
\]
When $R = \F_5$, we suppress the superscript and write $P_\Gamma$. Relabelling $\Gamma$ along a bijection $e : V \simeq W$ yields the multigraph $e(\Gamma)$ with edge list $\{(e(u), e(v)) : (u, v) \in E(\Gamma)\}$. The disjoint union $\Gamma_1 \sqcup \Gamma_2$ of multigraphs on $\mathrm{Fin}(2m_1)$ and $\mathrm{Fin}(2m_2)$ is placed on $\mathrm{Fin}(2(m_1 + m_2))$ with $\Gamma_1$ on the first $2m_1$ vertices and $\Gamma_2$ shifted by $2m_1$.

To build our canonical cubic multigraphs with explicit orientations matching the formalization, we first define a \emph{digon chain}. For $n \ge 1$, distinct vertices $p, q \in \mathrm{Fin}(n)$, and integers $s, \mathrm{base} \ge 0$ with $\mathrm{base} + 2s \le n$ and $p, q \notin \{\mathrm{base}, \dots, \mathrm{base} + 2s - 1\}$, let $D_n(p, q; s, \mathrm{base})$ be the oriented edge list defined recursively by
\begin{align*}
  D_n(p, q; 0, \mathrm{base}) &:= [(p, q)], \\
  D_n(p, q; s + 1, \mathrm{base}) &:= (p, u) :: (u, v) :: (u, v) :: D_n(v, q; s, \mathrm{base} + 2),
\end{align*}
where $u = \mathrm{base}$ and $v = \mathrm{base} + 1$. Each inserted pair $(u, v)$ forms a \emph{digon} with both parallel edges oriented $u \to v$, entry edge $p \to u$, and exit edge leaving $v$, so every internal vertex of the chain has degree $3$ and $p, q$ each receive degree $1$.

\begin{definition}[Canonical Cubic Components]
\label{def:canonical-components}
We define three infinite families of oriented loopless cubic multigraphs (Figure~\ref{fig:bases}):
\begin{enumerate}
  \item \emph{Necklaces} $N_{k+1}$ ($k \ge 0$) on $\mathrm{Fin}(2(k+1))$: the two parallel edges $(0,1), (0,1)$ together with the $k$-digon chain $D_{2(k+1)}(0, 1; k, 2)$. At $k = 0$, $N_1 = \theta$ is the triple-edge multigraph on $\{0,1\}$ with $P_\theta = (x_0 - x_1)^3$.
  \item \emph{Decorated triangular prisms} $P[s, t]$ ($s, t \ge 0$) on $\mathrm{Fin}(2(3+s+t))$: the seven core edges
  \[
    (0,1),\; (2,3),\; (4,5),\; (0,2),\; (2,4),\; (1,3),\; (3,5),
  \]
  together with $D_{2(3+s+t)}(4, 0; s, 6)$ and $D_{2(3+s+t)}(5, 1; t, 6 + 2s)$. At $s = t = 0$, $P[0,0]$ is the triangular prism on $\{0,\dots,5\}$ with core triangles $(0,2,4)$ and $(1,3,5)$ and cross-chords $(0,1), (2,3), (4,5)$.
  \item \emph{Corner components} $K_4(s)$ ($s \ge 0$) on $\mathrm{Fin}(2(2+s))$: the five core edges
  \[
    (0,1),\; (0,2),\; (0,3),\; (1,2),\; (2,3),
  \]
  together with $D_{2(2+s)}(1, 3; s, 4)$. At $s = 0$, $K_4(0) = K_4$ is the complete graph on $\{0,1,2,3\}$ with the standard Vandermonde orientation $(i, j)$ for all $0 \le i < j \le 3$.
\end{enumerate}
\end{definition}

For any integer $b \ge 0$, let $H_1^{(b)}$ denote the \emph{standard $K_4$-factor} on $\mathrm{Fin}(4b)$ obtained as the disjoint union of $b$ copies of $K_4(0)$ on the consecutive blocks $\{4r, 4r+1, 4r+2, 4r+3\}$ ($0 \le r < b$). For any permutation $\sigma \in S_{4b}$, let $H_\sigma := \sigma(H_1^{(b)})$ denote the relabelled $K_4$-factor. Given any oriented loopless multigraph $\Gamma$ on $\mathrm{Fin}(4b)$, its \emph{central coefficient} against $H_\sigma$ is
\begin{equation}
\label{eq:central-coeff}
  c(\Gamma, \sigma) := \left[\prod_{i=0}^{4b-1} x_i^3\right]\!\bigl(P_\Gamma(x)\, P_{H_\sigma}(x)\bigr) \in \F_5.
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  vtx/.style={circle,draw=linknavy,fill=softfill,thick,minimum size=17pt,inner sep=1pt,font=\footnotesize\bfseries},
  term/.style={circle,draw=mutedslate,fill=white,thick,minimum size=17pt,inner sep=1pt,font=\footnotesize},
  ed/.style={->,thick,draw=linknavy,shorten >=1pt,shorten <=1pt},
  ded/.style={->,thick,draw=accentbrick,shorten >=1pt,shorten <=1pt},
  boxlbl/.style={font=\small\bfseries,text=linknavy},
  sublbl/.style={font=\footnotesize,text=mutedslate}
]

\begin{scope}[shift={(-4.8,0)}]
  \node[vtx] (t0) at (0, 1.35) {$0$};
  \node[vtx] (t1) at (0, -0.35) {$1$};
  \draw[ed] (t0) -- (t1);
  \draw[ed,bend right=32] (t0) to (t1);
  \draw[ded,bend left=32] (t0) to (t1);
  \node[boxlbl] at (0, -1.05) {$\theta = N_1$};
  \node[sublbl] at (0, -1.45) {$\pi(\theta) \equiv 1 \pmod 5$};
\end{scope}

\begin{scope}[shift={(-0.95,0)}]
  \node[vtx] (k0) at (0, 1.45) {$0$};
  \node[vtx] (k1) at (-1.15, -0.25) {$1$};
  \node[vtx] (k2) at (0, 0.32) {$2$};
  \node[vtx] (k3) at (1.15, -0.25) {$3$};
  \draw[ed] (k0) -- (k1);
  \draw[ed] (k0) -- (k2);
  \draw[ed] (k0) -- (k3);
  \draw[ed] (k1) -- (k2);
  \draw[ed] (k2) -- (k3);
  \draw[ded] (k1) -- (k3);
  \node[boxlbl] at (0, -1.05) {$K_4 = K_4(0)$};
  \node[sublbl] at (0, -1.45) {$\pi(K_4) \equiv 4 \pmod 5$};
\end{scope}

\begin{scope}[shift={(4.15,0)}]
  \node[vtx] (p0) at (-1.55, 1.35) {$0$};
  \node[vtx] (p2) at (-0.65, 0.50) {$2$};
  \node[vtx] (p4) at (-1.55, -0.35) {$4$};
  \node[vtx] (p1) at (1.55, 1.35) {$1$};
  \node[vtx] (p3) at (0.65, 0.50) {$3$};
  \node[vtx] (p5) at (1.55, -0.35) {$5$};
  \draw[ed] (p0) -- (p1);
  \draw[ed] (p2) -- (p3);
  \draw[ed] (p4) -- (p5);
  \draw[ed] (p0) -- (p2);
  \draw[ed] (p2) -- (p4);
  \draw[ded] (p4) -- (p0);
  \draw[ed] (p1) -- (p3);
  \draw[ed] (p3) -- (p5);
  \draw[ded] (p5) -- (p1);
  \node[boxlbl] at (0, -1.05) {$P[0,0]$};
  \node[sublbl] at (0, -1.45) {$\pi(P[0,0]) \equiv 4 \pmod 5$};
\end{scope}

\draw[draw=mutedslate!35,thin] (-6.3,-2.02) -- (6.3,-2.02);

\begin{scope}[shift={(-5.15,-3.12)}]
  \node[term] (dp) at (0, 0) {$p$};
  \node[vtx] (du) at (1.50, 0) {$u$};
  \node[vtx] (dv) at (3.20, 0) {$v$};
  \node[term] (dq) at (4.70, 0) {$q$};
  \draw[ded] (dp) -- (du);
  \draw[ded,bend left=22] (du) to (dv);
  \draw[ded,bend right=22] (du) to (dv);
  \draw[ded] (dv) -- (dq);

  \node[font=\large,text=accentbrick] at (6.30, 0) {$\Longrightarrow$};
  \node[font=\footnotesize,text=accentbrick] at (6.30, 0.44) {$\times 2 \pmod 5$};

  \node[term] (ep) at (7.95, 0) {$p$};
  \node[term] (eq) at (10.30, 0) {$q$};
  \draw[ded] (ep) -- (eq);
  \node[font=\footnotesize,text=mutedslate] at (9.12, 0.36) {$2\,(x_p - x_q)$};

  \node[sublbl] at (5.15, -0.82) {Single-digon contraction: $I\bigl((x_p - x_u)(x_u - x_v)^2(x_v - x_q)\bigr) = 2\,(x_p - x_q)$ in $\F_5$.};
\end{scope}

\end{tikzpicture}
\caption{Top: the three base oriented cubic multigraphs $\theta$, $K_4$, and $P[0,0]$ with their exact vertex labels, edge orientations, and $\pi$-invariants in $\F_5$. Coloured edges mark the edges subdivided by digon chains in $N_{k+1}$ (one edge $0 \to 1$), $K_4(s)$ (edge $1 \to 3$), and $P[s,t]$ (edges $4 \to 0$ and $5 \to 1$). Bottom: the single-digon contraction identity (Proposition~\ref{prop:digon}).}
\label{fig:bases}
\end{figure}

\subsection{Canonical Cubic Padding Lemma}

A subset $S \subseteq V$ is \emph{$G$-closed} if no edge of $G$ crosses between $S$ and $V \setminus S$. Say that a closed subset $S$ \emph{fits a circular order of length $n$} if there is a bijection $e : S \simeq \mathrm{Fin}(n)$ sending every $G$-edge inside $S$ to a cyclically adjacent pair $\{i, i+1 \bmod n\}$.

\begin{lemma}[Canonical Cubic Padding]
\label{lem:padding}
Let $G$ be a finite simple graph on $V$ with $\Delta(G) \le 2$, and let $p : V \to V$ be a $4$-block partition of $V$. Then there exist an integer $b \ge 0$, a list $cs$ of canonical components containing at most one corner component $K_4(s)$ and having total vertex count $4b$, a bijection $e : V \simeq \mathrm{Fin}(4b)$, and a permutation $\sigma \in S_{4b}$ such that, writing $\Gamma$ for the disjoint union of the components in $cs$:
\begin{enumerate}
  \item for every edge $uv \in E(G)$, either $(e(u), e(v)) \in E(\Gamma)$ or $(e(v), e(u)) \in E(\Gamma)$;
  \item for all $u, v \in V$, $u$ and $v$ are adjacent in $\operatorname{cliquesOf}(p)$ if and only if either $(e(u), e(v)) \in E(H_\sigma)$ or $(e(v), e(u)) \in E(H_\sigma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $b = |\mathrm{range}(p)|$. Since every fibre of $p$ has cardinality $4$, numbering the $b$ fibres and the $4$ elements inside each fibre gives a bijection $f : V \simeq \mathrm{Fin}(4b)$ such that $\lfloor f(u)/4 \rfloor = \lfloor f(v)/4 \rfloor \iff p(u) = p(v)$. Thus $|V| = 4b$ is even.

We first decompose any nonempty $G$-closed set $S \subseteq V$ into circularly ordered closed pieces, extracting isolated vertices first. If $S$ contains an isolated vertex $x$, then $T = \{x\}$ is closed and fits a circular order of length $1$. Otherwise $S$ has no isolated vertices; take a longest simple path $v_0, v_1, \dots, v_{n-1}$ in $S$. By maximality, neither $v_0$ nor $v_{n-1}$ has a neighbour in $S \setminus \{v_0, \dots, v_{n-1}\}$, and because $\Delta(G) \le 2$, every interior vertex $v_i$ ($0 < i < n - 1$) already has its two neighbours $v_{i-1}, v_{i+1}$ on the path. Hence $T = \{v_0, \dots, v_{n-1}\}$ is $G$-closed and fits the circular order of length $n$ (the only possible extra edge joins $v_0$ and $v_{n-1}$).

Observe how circularly ordered closed pieces embed into canonical components:
\begin{itemize}
  \item An even circular order of length $2(k+1)$ embeds in the necklace $N_{k+1}$ along the Hamiltonian cycle $0, 2, 3, \dots, 2k+1, 1$.
  \item Two disjoint odd circular orders of lengths $3 + 2s$ and $3 + 2t$ embed in the two sides $(0, 2, 4, 6, \dots, 5+2s)$ and $(1, 3, 5, 6+2s, \dots, 5+2s+2t)$ of the prism $P[s,t]$.
  \item Two disjoint singletons embed trivially in $\theta = N_1$.
  \item One singleton and one disjoint odd circular order of length $3 + 2s$ embed in the corner component $K_4(s)$, placing the singleton at vertex $0$ and the odd circular order along $(3, 2, 1, 4, \dots, 3+2s)$.
\end{itemize}

We now pack any $G$-closed set $S$ of even cardinality by strong induction on $|S|$. If $S = \emptyset$, take the empty list. Otherwise, extract a piece $T \subseteq S$ of size $n \ge 1$ as above. If $n$ is even, pack $T$ into a necklace $N_{n/2}$ and recurse on $S \setminus T$. If $n$ is odd, then $|S \setminus T|$ is odd and hence nonempty, so we extract a second piece $U \subseteq S \setminus T$ of size $m \ge 1$. If $m$ is even, pack $U$ into $N_{m/2}$ and recurse on $S \setminus U$. If both $n$ and $m$ are odd:
\begin{itemize}
  \item if $n = m = 1$, pack $T \cup U$ into $\theta = N_1$;
  \item if $n = 1$ and $m = 3 + 2s \ge 3$, then because isolates are extracted first, $S \setminus T$ has no isolated vertices; pack $T \cup U$ into the corner component $K_4(s)$ and recurse on $S \setminus (T \cup U)$, which now contains no isolated vertices and therefore uses zero corner components thereafter;
  \item if $n \ge 3$, then $S$ already has no isolated vertices, so $m \ge 3$ as well; write $n = 3 + 2s$, $m = 3 + 2t$, and pack $T \cup U$ into $P[s,t]$.
\end{itemize}
Applying this induction to $S = V$ produces the component list $cs$ (with at most one corner component) and a bijection $e : V \simeq \mathrm{Fin}(4b)$ satisfying~(1). Finally, set $\sigma := e \circ f^{-1} \in S_{4b}$. Since two vertices in $H_1^{(b)}$ are adjacent if and only if they are distinct and share the same quotient $\lfloor i/4 \rfloor$, relabelling by $\sigma$ transports $\operatorname{cliquesOf}(p)$ precisely onto $H_\sigma$, giving~(2).
\end{proof}

\begin{remark}
The corner component $K_4(s)$ is genuinely needed when $G$ has an odd number of isolated vertices and at least one odd cycle, as in $G = C_3 \sqcup K_1$ on $4$ vertices: no loopless $2$-regular multigraph on $4$ vertices can contain $C_3 \sqcup K_1$ as a spanning subgraph, whereas $C_3 \sqcup K_1$ embeds directly into the cubic graph $K_4 = K_4(0)$. Whenever $G$ is $2$-regular (no isolated vertices or paths), zero corner components occur and $\Gamma = G \cup M$ is simply $G$ union an explicit perfect matching of chords.
\end{remark}

\subsection{Subgraph Monotonicity and Combinatorial Nullstellensatz}

\begin{lemma}[Subgraph Monotonicity]
\label{lem:monotonicity}
Under the embedding of Lemma~\ref{lem:padding}, if $c(\Gamma, \sigma) \ne 0$ in $\F_5$, then for every linear order on $V$ there exists $d : V \to \N$ with $d(v) \le 3$ for all $v \in V$ such that $[x^d]\,P_{G \cup H}^{\F_5}(x) \ne 0$.
\end{lemma}

\begin{proof}
Transporting variables by $e : V \simeq \mathrm{Fin}(4b)$ identifies $P_{G \cup H}^{\F_5}$ with the product
\[
  P_{e(G \cup H)}(x) = \prod_{\substack{u < v \\ uv \in E(G \cup H)}} \bigl(x_{e(u)} - x_{e(v)}\bigr) \in \F_5[x_0,\dots,x_{4b-1}].
\]
Every edge $uv \in E(G \cup H)$ lies in $E(G)$ or in $E(H)$, so by Lemma~\ref{lem:padding} it matches some oriented edge in the concatenated list $E(\Gamma) \mathbin{+\!+} E(H_\sigma)$ up to orientation reversal. Because the edges of the simple union $G \cup H$ are pairwise distinct unordered pairs, distinct edges of $G \cup H$ select distinct entries in $E(\Gamma) \mathbin{+\!+} E(H_\sigma)$ (even when $G$ and $H$ share edges or $\Gamma$ contains parallel edges). Deleting one matching entry at a time yields a polynomial divisibility
\[
  P_\Gamma(x)\, P_{H_\sigma}(x) = P_{e(G \cup H)}(x)\, Q(x)
\]
for some $Q \in \F_5[x_0, \dots, x_{4b-1}]$. Extracting the coefficient of $\prod_{i=0}^{4b-1} x_i^3$ gives
\[
  c(\Gamma, \sigma) = \sum_{\alpha + \beta = \mathbf{3}} \bigl([x^\alpha]\,P_{e(G \cup H)}\bigr)\bigl([x^\beta]\,Q\bigr).
\]
Since $c(\Gamma, \sigma) \ne 0$, some summand has $[x^\alpha]\,P_{e(G \cup H)} \ne 0$ with $\alpha_i \le 3$ for all $i$. Setting $d(v) := \alpha_{e(v)}$ gives $d(v) \le 3$ for every $v \in V$ and $[x^d]\,P_{G \cup H}^{\F_5} \ne 0$.
\end{proof}

\begin{lemma}[Nullstellensatz Reduction]
\label{lem:nullstellensatz}
Theorem~\ref{thm:mod5-cert} implies Theorem~\ref{thm:choosable}.
\end{lemma}

\begin{proof}
Fix a linear order on $V$ and let $d : V \to \N$ satisfy $d(v) \le 3$ and $[x^d]\,P_{G \cup H}^{\F_5} \ne 0$. Under the ring homomorphisms $\Z \to \F_5$ and $\Z \hookrightarrow \Q$, the integer polynomial $P_{G \cup H}^{\Z}$ reduces to $P_{G \cup H}^{\F_5}$ and embeds into $P_{G \cup H}^{\Q}$, so $[x^d]\,P_{G \cup H}^{\Z} \ne 0$ and hence $[x^d]\,P_{G \cup H}^{\Q} \ne 0$. Because $P_{G \cup H}^{\Q}$ is homogeneous of degree $|E(G \cup H)|$, the nonzero monomial $x^d$ achieves its total degree: $\deg(P_{G \cup H}^{\Q}) = \sum_{v \in V} d(v)$.

Now let $L : V \to \mathrm{Finset}(\alpha)$ satisfy $|L(v)| \ge 4 > d(v)$ for every $v \in V$. Since $U := \bigcup_{v \in V} L(v)$ is finite, fix an injection $\iota : U \hookrightarrow \Q$ and set $L'(v) := \iota(L(v)) \subset \Q$, which preserves $|L'(v)| = |L(v)| > d(v)$. By Alon's Combinatorial Nullstellensatz~\cite{Alon1999} over the field $\Q$, there exists $g : V \to \Q$ with $g(v) \in L'(v)$ for all $v$ and $P_{G \cup H}^{\Q}(g) \ne 0$. Hence $g(u) \ne g(v)$ for every edge $uv \in E(G \cup H)$, and pulling $g$ back along $\iota$ yields a proper $L$-list colouring of $G \cup H$.
\end{proof}

Lifting from $\F_5$ through $\Z$ to $\Q$ is essential here: $\F_5$ has only five elements, whereas the combined palette $\bigcup_v L(v)$ in Theorem~\ref{thm:choosable} can be arbitrarily large. Note also that by the Alon-Tarsi Theorem~\cite{AlonTarsi1992}, nonvanishing of $[x^d]\,P_{G \cup H}^{\Z}$ with $d(v) \le 3$ directly implies $\AT(G \cup H) \le 4$.

\section{\texorpdfstring{$C_5$-Orthogonality in $\SL_2(\F_5)$ and the Mod-$5$ Swap Lemma}{C5-Orthogonality in SL2(F5) and the Mod-5 Swap Lemma}}
\label{sec:c5}

Throughout this section we work over the finite field $\F_5$. Let $V = \Sym^3(\F_5^2) \cong \F_5^4$ be the space of polynomials of degree at most $3$ in one variable, with basis $1, x, x^2, x^3$ (identifying $x^j$ with the homogeneous binary cubic $x^j y^{3-j}$). We represent tensors in $V^{\otimes n}$ by their coordinate arrays $T : \{0,1,2,3\}^n \to \F_5$, corresponding bijectively to polynomials
\[
  \Phi(T) := \sum_{a \in \{0,1,2,3\}^n} T(a) \prod_{i=0}^{n-1} x_i^{a_i} \in \F_5[x_0, \dots, x_{n-1}]
\]
of degree at most $3$ in each variable. Every loopless cubic multigraph $\Gamma$ on $\mathrm{Fin}(n)$ has $\deg_{x_i}(P_\Gamma) \le 3$ for each $i$, so its coefficient array $\mathbf{T}_\Gamma(a) := [x^a]\,P_\Gamma$ belongs to $V^{\otimes n}$ and satisfies $\Phi(\mathbf{T}_\Gamma) = P_\Gamma$.

\subsection{The Skew Pairing and Unipotent Translation Action}

For $j \in \{0,1,2,3\}$, write $\bar{j} := 3 - j$ and define the skew weights
\begin{equation}
\label{eq:omega-weights}
  w_j := \frac{(-1)^j}{\binom{3}{j}} \in \F_5, \qquad (w_0, w_1, w_2, w_3) = (1, 3, 2, 4).
\end{equation}
Note that $w_{\bar{j}} = -w_j$. For any $n \ge 0$ and $a \in \{0,1,2,3\}^n$, set $\bar{a}_i := 3 - a_i$ and $w(a) := \prod_{i=0}^{n-1} w_{a_i}$, and define the bilinear pairing on $V^{\otimes n}$ by
\begin{equation}
\label{eq:pairing}
  \langle X, Y \rangle_n := \sum_{a \in \{0,1,2,3\}^n} w(a)\, X(a)\, Y(\bar{a}).
\end{equation}
Let $u = \begin{psmallmatrix} 1 & 1 \\ 0 & 1 \end{psmallmatrix} \in \SL_2(\F_5)$ generate the cyclic subgroup $C_5 \subset \SL_2(\F_5)$ of order $5$. On $V^{\otimes n}$, $u$ acts by simultaneous translation $x_i \mapsto x_i + 1$ in every variable, which in coordinates is the $n$-fold tensor power of the upper-triangular Pascal matrix:
\[
  (u \cdot X)(a) = \sum_{b \in \{0,1,2,3\}^n} \left(\prod_{i=0}^{n-1} \binom{b_i}{a_i}\right) X(b),
\]
so that $\Phi(u \cdot X)(x_0, \dots, x_{n-1}) = \Phi(X)(x_0 + 1, \dots, x_{n-1} + 1)$.

\begin{lemma}[Isometry and Translation Invariance]
\label{lem:isometry}
For every $n \ge 0$ and all $X, Y \in V^{\otimes n}$, we have $\langle u \cdot X, u \cdot Y \rangle_n = \langle X, Y \rangle_n$. Moreover, for every loopless cubic multigraph $\Gamma$ on $\mathrm{Fin}(n)$, $u \cdot \mathbf{T}_\Gamma = \mathbf{T}_\Gamma$.
\end{lemma}

\begin{proof}
By bilinearity and tensor-product multiplicativity over the $n$ slots, isometry reduces to the single-slot ($n = 1$) identity on basis vectors $e_a, e_b$ ($a, b \in \{0,1,2,3\}$):
\[
  \sum_{j=0}^3 w_j \binom{a}{j}\binom{b}{3-j} = \delta_{a+b,3}\, w_a \quad \text{in } \F_5.
\]
If $a + b < 3$, then every term has $j > a$ or $3 - j > b$, so the sum vanishes. If $a + b = 3$, the unique surviving index is $j = a$, giving $w_a$. If $a + b > 3$, observe that over $\Q$,
\[
  \frac{\binom{a}{j}\binom{b}{3-j}}{\binom{3}{j}} = \frac{a!\,b!}{3!\,(a-j)!\,(b-3+j)!} = \frac{a!\,b!}{3!\,(a+b-3)!}\binom{a+b-3}{a-j},
\]
and as $j$ runs from $3 - b$ to $a$, $r = a - j$ runs from $0$ to $a + b - 3$, so
\[
  \sum_{j=0}^3 \frac{(-1)^j}{\binom{3}{j}}\binom{a}{j}\binom{b}{3-j} = (-1)^a \frac{a!\,b!}{3!\,(a+b-3)!}\sum_{r=0}^{a+b-3} (-1)^r \binom{a+b-3}{r} = 0.
\]
Since $3! = 6$ and $(a + b - 3)! \in \{1, 2, 6\}$ are all invertible modulo $5$, the identity holds in $\F_5$.

Finally, for any cubic multigraph $\Gamma$, every factor $(x_i - x_j)$ of $P_\Gamma$ is invariant under simultaneous shift $x_k \mapsto x_k + 1$, so $\Phi(u \cdot \mathbf{T}_\Gamma) = P_\Gamma = \Phi(\mathbf{T}_\Gamma)$, and injectivity of $\Phi$ yields $u \cdot \mathbf{T}_\Gamma = \mathbf{T}_\Gamma$.
\end{proof}

\subsection{Explicit Free-Module Decomposition of \texorpdfstring{$V \otimes V$}{V tensor V}}

Let $e \in V \otimes V$ denote the tensor of $(x_0 - x_1)^3 = \sum_{j=0}^3 (-1)^{3-j}\binom{3}{j} x_0^j x_1^{3-j}$, so $e(a_0, a_1) = (-1)^{3-a_0}\binom{3}{a_0}$ when $a_0 + a_1 = 3$ and $0$ otherwise. Clearly $u \cdot e = e$, and swapping the two slots negates $e$. Let $N := \{w \in V \otimes V : \langle e, w \rangle_2 = 0\}$.

\begin{proposition}[$C_5$-Orthogonal Split of $V \otimes V$]
\label{prop:v2-split}
We have $\langle e, e \rangle_2 = 4 = -1$ in $\F_5$, and the three generators $g_i := x_0^{i+1} x_1^3 \in V \otimes V$ ($i \in \{0, 1, 2\}$) generate three pairwise disjoint $C_5$-orbits $g_{i, s} := u^s \cdot g_i$ ($s \in \F_5$) forming a basis of $N$. Consequently,
\[
  V \otimes V = \F_5 e \oplus N
\]
is an orthogonal direct sum of $C_5$-modules with $N \cong \F_5[C_5]^{\oplus 3}$ free of rank $3$.
\end{proposition}

\begin{proof}
We compute $\langle e, e \rangle_2$ term by term:
\[
  \langle e, e \rangle_2 = \sum_{j=0}^3 w_j w_{3-j}\, e(j, 3-j)\, e(3-j, j)
  = \sum_{j=0}^3 \left(-\frac{1}{\binom{3}{j}^2}\right)\left(-\binom{3}{j}^2\right) = \sum_{j=0}^3 1 = 4 \quad \text{in } \F_5.
\]
Next, each $g_i = x_0^{i+1} x_1^3$ is supported at $(i+1, 3)$, whose complement is $(2-i, 0)$; since $(2-i) + 0 = 2 - i \ne 3$, we have $e(2-i, 0) = 0$ and thus $\langle e, g_i \rangle_2 = 0$. By Lemma~\ref{lem:isometry} and $u \cdot e = e$, every translate $g_{i, s} = u^s \cdot g_i = (x_0 + s)^{i+1}(x_1 + s)^3$ lies in $N$.

To prove linear independence of the $15$ vectors $\{g_{i, s} : i \in \{0,1,2\},\, s \in \F_5\}$, suppose $\sum_{i, s} c_{i, s} g_{i, s} = 0$ with $c_{i, s} \in \F_5$. Define the cyclic difference operator $(\Delta c)_{i, s} := c_{i, s-1} - c_{i, s}$. Applying $u - \id$ to the relation shifts $g_{i, s} \mapsto g_{i, s+1}$ and yields $\sum_{i, s} (\Delta c)_{i, s} g_{i, s} = 0$. In characteristic $5$, the fifth difference vanishes identically:
\[
  (\Delta^5 c)_{i, s} = c_{i, s-5} - c_{i, s} = 0.
\]
Now suppose any coefficient array $c$ satisfies both $\sum_{i, s} c_{i, s} g_{i, s} = 0$ and $\Delta c = 0$. Then $c_{i, s} = c_i$ depends only on $i$, so $\sum_{i=0}^2 c_i \sum_{s \in \F_5} g_{i, s} = 0$. Extract the coefficient of $x_0^j x_1^0$ for $j \in \{0, 1, 2\}$:
\[
  \sum_{s \in \F_5} [x_0^j x_1^0]\,(x_0 + s)^{i+1}(x_1 + s)^3
  = \binom{i+1}{j} \sum_{s \in \F_5} s^{4 + i - j}.
\]
In $\F_5$, the power sum $\sum_{s \in \F_5} s^k$ equals $-1 = 4$ when $k > 0$ and $4 \mid k$, and equals $0$ otherwise. For $i, j \in \{0, 1, 2\}$, the exponent $k = 4 + i - j$ lies in $\{2, 3, 4, 5, 6\}$, so $4 \mid k$ if and only if $i = j$. Thus the $3 \times 3$ evaluation matrix at $(x_0^j x_1^0)_{j=0,1,2}$ is diagonal with entries
\[
  -(i+1) \equiv (4, 3, 2) \pmod 5,
\]
all nonzero in $\F_5$. Hence $c_0 = c_1 = c_2 = 0$. Descending five times from $\Delta^5 c = 0$ through $\Delta^4 c, \Delta^3 c, \Delta^2 c, \Delta c$ gives $c = 0$.

Finally, if $\lambda e + \sum_{i, s} c_{i, s} g_{i, s} = 0$, pairing with $e$ gives $4\lambda = 0$, so $\lambda = 0$ and then $c = 0$. Thus $\{e\} \cup \{g_{i,s}\}$ consists of $16$ linearly independent vectors in the $16$-dimensional space $V \otimes V$, so it is a basis of $V \otimes V$ and $\{g_{i,s}\}$ spans $N$.
\end{proof}

\subsection{Rank-1 Factorization in Every Even Arity}

For every $m \ge 0$, let $e^{\otimes m} \in V^{\otimes 2m}$ denote the $m$-fold tensor power of $e$ on consecutive pairs $(0,1), (2,3), \dots, (2m-2, 2m-1)$, with $e^{\otimes 0} = 1 \in \F_5$. Clearly $u \cdot e^{\otimes m} = e^{\otimes m}$ and $\langle e^{\otimes m}, e^{\otimes m} \rangle_{2m} = \langle e, e \rangle_2^m = (-1)^m$. Define the linear projection functional $\pi : V^{\otimes 2m} \to \F_5$ by
\begin{equation}
\label{eq:pi-def}
  \pi(X) := (-1)^m \langle e^{\otimes m}, X \rangle_{2m}.
\end{equation}
By construction, $\pi(e^{\otimes m}) = 1$, $\pi(u \cdot X) = \pi(X)$, and $\pi(X \otimes Y) = \pi(X)\pi(Y)$ for all $X \in V^{\otimes 2m_1}$ and $Y \in V^{\otimes 2m_2}$.

\begin{theorem}[$C_5$ Rank-$1$ Factorization]
\label{thm:rank1}
Let $m \ge 0$.
\begin{enumerate}
  \item For every $C_5$-invariant tensor $X \in (V^{\otimes 2m})^{C_5}$ and every $C_5$-invariant linear functional $L : V^{\otimes 2m} \to \F_5$ (satisfying $L(u \cdot Z) = L(Z)$ for all $Z$),
  \[
    L(X) = \pi(X)\, L(e^{\otimes m}) \quad \text{in } \F_5.
  \]
  \item For all $C_5$-invariant tensors $X, Y \in (V^{\otimes 2m})^{C_5}$,
  \[
    \langle X, Y \rangle_{2m} = (-1)^m\, \pi(X)\, \pi(Y) \quad \text{in } \F_5.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
We prove~(1) by induction on $m$. For $m = 0$, $V^{\otimes 0} = \F_5$ is $1$-dimensional with $X = \pi(X)\,e^{\otimes 0}$, so $L(X) = \pi(X)L(e^{\otimes 0})$.

For the inductive step from $m$ to $m + 1$, let $X \in (V^{\otimes 2(m+1)})^{C_5}$ and let $L : V^{\otimes 2(m+1)} \to \F_5$ be $C_5$-invariant. By Proposition~\ref{prop:v2-split}, expanding $X$ in the basis $\{e\} \cup \{g_{i, s}\}$ on the last two slots gives a unique representation
\[
  X = C_0 \otimes e + \sum_{i=0}^2 \sum_{s \in \F_5} C_{i, s} \otimes g_{i, s}, \qquad C_0, C_{i, s} \in V^{\otimes 2m}.
\]
Applying $u$ to both sides and using $u \cdot X = X$, $u \cdot e = e$, and $u \cdot g_{i, s} = g_{i, s+1}$, uniqueness of the basis expansion yields $u \cdot C_0 = C_0$ and $u \cdot C_{i, s} = C_{i, s+1}$ for all $i, s$. By $C_5$-invariance of $L$,
\[
  L(C_{i, s+1} \otimes g_{i, s+1}) = L\bigl(u \cdot (C_{i, s} \otimes g_{i, s})\bigr) = L(C_{i, s} \otimes g_{i, s}),
\]
so for each $i \in \{0, 1, 2\}$, all five terms $L(C_{i, s} \otimes g_{i, s})$ ($s \in \F_5$) are equal and their sum vanishes in $\F_5$. Consequently,
\[
  L(X) = L(C_0 \otimes e)
\]
for every $C_5$-invariant functional $L$. Taking $L = \pi$ gives $\pi(X) = \pi(C_0 \otimes e) = \pi(C_0)\pi(e) = \pi(C_0)$. For an arbitrary $C_5$-invariant $L$, the functional $L'(Z) := L(Z \otimes e)$ on $V^{\otimes 2m}$ is also $C_5$-invariant, so the induction hypothesis applied to $C_0 \in (V^{\otimes 2m})^{C_5}$ gives
\[
  L(X) = L'(C_0) = \pi(C_0)\, L'(e^{\otimes m}) = \pi(X)\, L(e^{\otimes (m+1)}).
\]

To prove~(2), note that by Lemma~\ref{lem:isometry} and $C_5$-invariance of $Y$ and $e^{\otimes m}$, the functionals $Z \mapsto \langle Z, Y \rangle_{2m}$ and $Z \mapsto \langle e^{\otimes m}, Z \rangle_{2m}$ are both $C_5$-invariant. Applying~(1) twice gives
\[
  \langle X, Y \rangle_{2m} = \pi(X)\langle e^{\otimes m}, Y \rangle_{2m} = \pi(X)\pi(Y)\langle e^{\otimes m}, e^{\otimes m} \rangle_{2m} = (-1)^m \pi(X)\pi(Y). \qedhere
\]
\end{proof}

\subsection{Sign-Equivariance, the Mod-5 Swap Lemma, and Multiplicativity}

For a loopless cubic multigraph $\Gamma$ on $\mathrm{Fin}(2m)$, write $\pi(\Gamma) := \pi(\mathbf{T}_\Gamma) \in \F_5$. Let $S_{2m}$ act on $V^{\otimes 2m}$ by permuting tensor slots: $(\sigma \cdot X)(a) := X(a \circ \sigma)$, corresponding under $\Phi$ to relabelling variables $x_i \mapsto x_{\sigma(i)}$ so that $\mathbf{T}_{\sigma(\Gamma)} = \sigma \cdot \mathbf{T}_\Gamma$.

\begin{theorem}[Factorization, Mod-$5$ Swap Lemma, and Multiplicativity]
\label{thm:swap}
Let $b, m, m_1, m_2 \ge 0$.
\begin{enumerate}
  \item For every $X \in (V^{\otimes 2m})^{C_5}$ and $\sigma \in S_{2m}$, $\pi(\sigma \cdot X) = \sgn(\sigma)\,\pi(X)$ in $\F_5$.
  \item For every loopless cubic multigraph $\Gamma$ on $\mathrm{Fin}(4b)$ and every $\sigma \in S_{4b}$,
  \[
    c(\Gamma, \sigma) = (-1)^b\, \pi(\Gamma)\, \pi(H_\sigma) \quad \text{in } \F_5.
  \]
  \item \emph{(Mod-$5$ Swap Lemma.)} For every loopless cubic multigraph $\Gamma$ on $\mathrm{Fin}(4b)$ and all $\sigma, \tau \in S_{4b}$,
  \[
    c(\Gamma, \tau\sigma) = \sgn(\tau)\, c(\Gamma, \sigma) \quad \text{in } \F_5.
  \]
  \item \emph{(Disjoint-Union Multiplicativity.)} For all loopless cubic multigraphs $\Gamma_1$ on $\mathrm{Fin}(2m_1)$ and $\Gamma_2$ on $\mathrm{Fin}(2m_2)$,
  \[
    \pi(\Gamma_1 \sqcup \Gamma_2) = \pi(\Gamma_1)\, \pi(\Gamma_2) \quad \text{in } \F_5.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Slot permutations commute with the diagonal $C_5$-action, so $L_\sigma(Z) := \pi(\sigma \cdot Z)$ is a $C_5$-invariant linear functional. By Theorem~\ref{thm:rank1}(1), $\pi(\sigma \cdot X) = \chi(\sigma)\,\pi(X)$ where $\chi(\sigma) := \pi(\sigma \cdot e^{\otimes m})$. Applying this to $X = \sigma \cdot e^{\otimes m} \in (V^{\otimes 2m})^{C_5}$ shows $\chi(\tau\sigma) = \chi(\tau)\chi(\sigma)$, and $\chi(\id) = \pi(e^{\otimes m}) = 1$, so $\chi : S_{2m} \to \F_5^\times$ is a homomorphism. For $m \ge 1$, the transposition $(0\,1)$ negates the first factor $e$ of $e^{\otimes m}$ while fixing the remaining $m - 1$ factors, so $\chi((0\,1)) = \pi(-e^{\otimes m}) = -1$. Since all transpositions are conjugate in $S_{2m}$ and generate $S_{2m}$, $\chi(\sigma) = \sgn(\sigma)$ for all $\sigma \in S_{2m}$.

(2) Because both $\Gamma$ and $H_\sigma$ are cubic, every variable has degree at most $3$ in $P_\Gamma$ and $P_{H_\sigma}$, so expanding~\eqref{eq:central-coeff} gives
\[
  c(\Gamma, \sigma) = \sum_{a \in \{0,1,2,3\}^{4b}} \mathbf{T}_\Gamma(a)\, \mathbf{T}_{H_\sigma}(\bar{a}).
\]
On a single copy of $K_4$, $P_{K_4}(x) = \prod_{0 \le i < j \le 3} (x_i - x_j)$ is alternating under transposition of any two variables. Hence every monomial $x^a$ with nonzero coefficient in $P_{K_4}$ has four distinct exponents, meaning that $a$ (and therefore $\bar{a}$) is a permutation of $(0, 1, 2, 3)$. Across one block, the product of skew weights is therefore constant:
\[
  w_0 w_1 w_2 w_3 = 1 \cdot 3 \cdot 2 \cdot 4 = 24 \equiv 4 \equiv -1 \pmod 5.
\]
Taking the product over $b$ disjoint $K_4$-blocks and relabelling by $\sigma$, every $a$ with $\mathbf{T}_{H_\sigma}(\bar{a}) \ne 0$ satisfies $w(a) = (-1)^b$. Multiplying each nonzero summand by $(-1)^b w(a) = 1$ gives
\[
  c(\Gamma, \sigma) = (-1)^b \sum_{a \in \{0,1,2,3\}^{4b}} w(a)\, \mathbf{T}_\Gamma(a)\, \mathbf{T}_{H_\sigma}(\bar{a}) = (-1)^b \langle \mathbf{T}_\Gamma, \mathbf{T}_{H_\sigma} \rangle_{4b}.
\]
By Lemma~\ref{lem:isometry}, both $\mathbf{T}_\Gamma$ and $\mathbf{T}_{H_\sigma}$ are $C_5$-invariant. Applying Theorem~\ref{thm:rank1}(2) with $m = 2b$ (so $(-1)^{2b} = 1$) yields $c(\Gamma, \sigma) = (-1)^b \pi(\Gamma)\pi(H_\sigma)$.

(3) Since $H_{\tau\sigma} = \tau(H_\sigma)$, we have $\mathbf{T}_{H_{\tau\sigma}} = \tau \cdot \mathbf{T}_{H_\sigma}$. By~(1) and Lemma~\ref{lem:isometry}, $\pi(H_{\tau\sigma}) = \sgn(\tau)\,\pi(H_\sigma)$, so~(2) gives $c(\Gamma, \tau\sigma) = \sgn(\tau)\,c(\Gamma, \sigma)$.

(4) Since $P_{\Gamma_1 \sqcup \Gamma_2}$ is the product of $P_{\Gamma_1}$ and $P_{\Gamma_2}$ in disjoint variable sets, $\mathbf{T}_{\Gamma_1 \sqcup \Gamma_2} = \mathbf{T}_{\Gamma_1} \otimes \mathbf{T}_{\Gamma_2}$, and multiplicativity of $\pi$ on tensor products gives $\pi(\Gamma_1 \sqcup \Gamma_2) = \pi(\Gamma_1)\pi(\Gamma_2)$.
\end{proof}

\begin{remark}[A Genuinely Modular Phenomenon]
\label{rem:modular}
The Mod-$5$ Swap Lemma has no characteristic-$0$ counterpart. Over $\Q$, the sign-isotypic component of $\Sym^3(\Q^2)^{\otimes 4b}$ is $\Lambda^{4b}(\Sym^3(\Q^2)) = 0$ for every $b \ge 2$ because $\dim \Sym^3(\Q^2) = 4$, so no nonzero $S_{4b}$-alternating functional exists on the $\SL_2$-invariants over $\Q$. In characteristic $5$, however, $V = \Sym^3(\F_5^2)$ becomes an odd invertible object modulo negligible summands, with $V \otimes V = \F_5 e \oplus N$ ($N$ projective over $C_5$). Our proof isolates this modular cancellation using only the five-element subgroup $C_5$.
\end{remark}

\section{Weighted Evaluation, Digon Contraction, and Base Values}
\label{sec:contraction}

\subsection{Pairwise Weighted Evaluation of \texorpdfstring{$\pi$}{pi}}

To evaluate $\pi(\Gamma)$ by hand on all canonical components, we express $\pi$ as a finite weighted sum of polynomial evaluations over $\F_5$. Define the pair weight $\mu : \F_5^2 \to \F_5$ and the linear functional $I : \F_5^{\F_5^2} \to \F_5$ by
\begin{equation}
\label{eq:mass-def}
  \mu(a, b) := ab\bigl(a^3 + 3a^2b + 2ab^2 - b^3\bigr) = \sum_{r=0}^3 w_r\, a^{4-r} b^{r+1}, \qquad
  I(f) := \sum_{(a, b) \in \F_5^2} \mu(a, b)\, f(a, b).
\end{equation}

\begin{proposition}[Pairwise Evaluation Formula]
\label{prop:eval}
The linear functional $I$ satisfies:
\begin{enumerate}
  \item For all $i, j \in \{0, 1, 2, 3\}$,
  \[
    I(a^i b^j) = \begin{cases} w_i & \text{if } i + j = 3, \\ 0 & \text{otherwise.} \end{cases}
  \]
  \item For every loopless cubic multigraph $\Gamma$ on $\mathrm{Fin}(2m)$,
  \[
    \pi(\Gamma) = \sum_{(c_0, \dots, c_{m-1}) \in (\F_5^2)^m} \left(\prod_{r=0}^{m-1} \mu(c_r)\right) P_\Gamma(a_0, b_0, \dots, a_{m-1}, b_{m-1}) \quad \text{in } \F_5,
  \]
  where $c_r = (a_r, b_r)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Expanding~\eqref{eq:mass-def},
\[
  I(a^i b^j) = \sum_{r=0}^3 w_r \left(\sum_{a \in \F_5} a^{4 - r + i}\right)\!\left(\sum_{b \in \F_5} b^{r + 1 + j}\right).
\]
Since $0 \le r, i, j \le 3$, both exponents $4 - r + i$ and $r + 1 + j$ lie in $\{1, \dots, 7\}$, where the unique multiple of $4$ is $4$. Thus the first inner sum is $-1$ if $r = i$ and $0$ otherwise; when $r = i$, the second inner sum is $-1$ if $i + 1 + j = 4$ (i.e.\ $i + j = 3$) and $0$ otherwise. Because $(-1)(-1) = 1$, we obtain $I(a^i b^j) = \delta_{i+j, 3}\, w_i$.

(2) On a single pair ($m = 1$) and a basis monomial $e_{i, j} = x_0^i x_1^j$, the definition~\eqref{eq:pi-def} gives $\pi(e_{i, j}) = (-1) w_{\bar{i}} w_{\bar{j}}\, e(\bar{i}, \bar{j})$. This vanishes unless $\bar{i} + \bar{j} = 3$, i.e.\ $i + j = 3$, in which case $\bar{j} = i$ and
\[
  \pi(e_{i, 3-i}) = (-1) \cdot w_{\bar{i}} w_i \cdot (-1)^{3 - \bar{i}}\binom{3}{\bar{i}}
  = (-1)\left(-\frac{1}{\binom{3}{i}^2}\right)(-1)^i \binom{3}{i} = \frac{(-1)^i}{\binom{3}{i}} = w_i = I(a^i b^{3-i}).
\]
Taking the product over $r = 0, \dots, m - 1$ shows that the right-hand side of~(2) agrees with $\pi$ on every basis monomial $\prod_{r=0}^{m-1} x_{2r}^{i_r} x_{2r+1}^{j_r}$ of $V^{\otimes 2m}$. By linearity and $\Phi(\mathbf{T}_\Gamma) = P_\Gamma$, the identity holds for $\Gamma$.
\end{proof}

\subsection{Cross-Quadratic Contraction and Digon Contraction}

The evaluation formula of Proposition~\ref{prop:eval}(2) allows us to integrate out matched pairs $(a, b) \in \F_5^2$ one at a time in any order.

\begin{lemma}[Cross-Quadratic Contraction]
\label{lem:cross}
For all $c_0, c_1, c_2, d_0, d_1, d_2 \in \F_5$,
\begin{equation}
\label{eq:cross}
  I\bigl((a - b)(c_0 + c_1 a + c_2 a^2)(d_0 + d_1 b + d_2 b^2)\bigr) = 2(c_0 d_2 + c_2 d_0) - c_1 d_1.
\end{equation}
In particular, for any $\alpha, \beta, \gamma, \delta \in \F_5$,
\begin{equation}
\label{eq:between}
  I\bigl((a - b)(a - \alpha)(a - \beta)(b - \gamma)(b - \delta)\bigr) = 2(\alpha\beta + \gamma\delta) - (\alpha + \beta)(\gamma + \delta).
\end{equation}
\end{lemma}

\begin{proof}
For $i, j \in \{0, 1, 2\}$, Proposition~\ref{prop:eval}(1) gives $I((a - b) a^i b^j) = I(a^{i+1} b^j) - I(a^i b^{j+1})$, which vanishes unless $i + j = 2$. The three nonzero entries are:
\[
  w_1 - w_0 = 3 - 1 = 2, \qquad w_2 - w_1 = 2 - 3 = -1, \qquad w_3 - w_2 = 4 - 2 = 2
\]
for $(i, j) = (0, 2), (1, 1), (2, 0)$ respectively. Expanding the product by bilinearity gives~\eqref{eq:cross}, and setting $(c_0, c_1, c_2) = (\alpha\beta, -(\alpha+\beta), 1)$ and $(d_0, d_1, d_2) = (\gamma\delta, -(\gamma+\delta), 1)$ gives~\eqref{eq:between}.
\end{proof}

\begin{proposition}[Single-Digon and Chain Contraction]
\label{prop:digon}
For all $p, q \in \F_5$,
\[
  I\bigl((p - a)(a - b)^2(b - q)\bigr) = 2(p - q) \quad \text{in } \F_5.
\]
Consequently, for all $k, s, t \ge 0$,
\[
  \pi(N_{k+1}) = 2^k \pi(\theta), \qquad
  \pi(K_4(s)) = 2^s \pi(K_4), \qquad
  \pi(P[s, t]) = 2^{s+t} \pi(P[0,0]) \quad \text{in } \F_5.
\]
\end{proposition}

\begin{proof}
Write $(p - a)(a - b)^2(b - q) = (a - b)\bigl[(p a - a^2)(-q + b) - (p - a)(-q b + b^2)\bigr]$. Applying~\eqref{eq:cross} to each term gives
\[
  \bigl(2(0 \cdot 0 + (-1)(-q)) - p \cdot 1\bigr) - \bigl(2(p \cdot 1 + 0 \cdot 0) - (-1)(-q)\bigr)
  = (2q - p) - (2p - q) = 3q - 3p = 2(p - q)
\]
in $\F_5$. Inducting on $s$, integrating out the $s$ internal vertex pairs of any $s$-digon chain $D_n(p, q; s, \mathrm{base})$ replaces the chain factor in Proposition~\ref{prop:eval}(2) by $2^s(x_p - x_q)$. Because every canonical component in Definition~\ref{def:canonical-components} places each digon on a consecutive even-odd vertex pair $(2r, 2r+1)$, contracting the digon chains yields the three stated identities immediately.
\end{proof}

\subsection{The Three Hand-Computed Base Values}

\begin{proposition}[Three Base Values]
\label{prop:bases}
In $\F_5$,
\[
  \pi(\theta) = 1, \qquad \pi(K_4) = 4, \qquad \pi(P[0,0]) = 4.
\]
\end{proposition}

\begin{proof}
We compute each value directly via Proposition~\ref{prop:eval}(2) and Lemma~\ref{lem:cross}.

\medskip
\noindent\textbf{1. Triple edge $\theta$.} Since $\mathbf{T}_\theta = e$, we already have $\pi(\theta) = \pi(e) = 1$. Equivalently, expanding $(a - b)^3 = (a - b)(a^2 - 2ab + b^2)$ and applying~\eqref{eq:cross} gives
\[
  \pi(\theta) = I\bigl((a - b)^3\bigr) = 2 - 2(-1) + 2 = 6 = 1 \quad \text{in } \F_5.
\]

\medskip
\noindent\textbf{2. Complete graph $K_4$.} Group the four vertices into pairs $x = (x_0, x_1)$ and $y = (x_2, x_3)$. The six edges of $K_4$ give
\[
  P_{K_4}(x, y) = (x_0 - x_1)(y_0 - y_1)(y_0 - x_0)(y_0 - x_1)(y_1 - x_0)(y_1 - x_1),
\]
where reversing the four cross-factors $(x_0 - y_0)(x_0 - y_1)(x_1 - y_0)(x_1 - y_1)$ contributes $(-1)^4 = +1$. Integrating out $y$ via~\eqref{eq:between} with $(\alpha, \beta, \gamma, \delta) = (x_0, x_1, x_0, x_1)$ gives
\[
  I_y\bigl((y_0 - y_1)(y_0 - x_0)(y_0 - x_1)(y_1 - x_0)(y_1 - x_1)\bigr)
  = 2(x_0 x_1 + x_0 x_1) - (x_0 + x_1)^2 = -(x_0 - x_1)^2.
\]
Multiplying by $(x_0 - x_1)$ and integrating out $x$ yields
\[
  \pi(K_4) = -I_x\bigl((x_0 - x_1)^3\bigr) = -\pi(\theta) = -1 = 4 \quad \text{in } \F_5.
\]

\medskip
\noindent\textbf{3. Triangular prism $P[0,0]$.} Group the six vertices into pairs $x = (x_0, x_1)$, $y = (x_2, x_3)$, $z = (x_4, x_5)$. From Definition~\ref{def:canonical-components}, reversing the two factors $(y_0 - z_0)(y_1 - z_1)$ (sign $(-1)^2 = +1$) gives
\[
  P_{P[0,0]}(x, y, z) = (x_0 - x_1)(y_0 - y_1)(x_0 - y_0)(x_1 - y_1)\cdot (z_0 - z_1)(z_0 - x_0)(z_0 - y_0)(z_1 - x_1)(z_1 - y_1).
\]
First, integrate out $z$ via~\eqref{eq:between} with $(\alpha, \beta, \gamma, \delta) = (x_0, y_0, x_1, y_1)$ to obtain the residual quadratic
\[
  R(x, y) := 2(x_0 y_0 + x_1 y_1) - (x_0 + y_0)(x_1 + y_1)
  = (2x_0 - x_1) y_0 + (2x_1 - x_0) y_1 - y_0 y_1 - x_0 x_1.
\]
Next, write $a = x_0$, $b = x_1$, note that $(x_0 - y_0)(x_1 - y_1) = (y_0 - a)(y_1 - b)$, and integrate out $y$ term by term using~\eqref{eq:cross}:
\begin{align*}
  I_y\bigl((y_0 - y_1)(y_0^2 - a y_0)(y_1 - b)\bigr) &= 2(0 + (-b)) - (-a)(1) = a - 2b, \\
  I_y\bigl((y_0 - y_1)(y_0 - a)(y_1^2 - b y_1)\bigr) &= 2((-a) + 0) - (1)(-b) = b - 2a, \\
  I_y\bigl((y_0 - y_1)(y_0^2 - a y_0)(y_1^2 - b y_1)\bigr) &= 2(0 + 0) - (-a)(-b) = -ab, \\
  I_y\bigl((y_0 - y_1)(y_0 - a)(y_1 - b)\bigr) &= 2(0 + 0) - (1)(1) = -1.
\end{align*}
Combining the four terms of $R(x, y)$ gives the exact polynomial identity
\begin{align*}
  I_y\bigl((y_0 - y_1)(y_0 - a)(y_1 - b)\, R(x, y)\bigr)
  &= (2a - b)(a - 2b) + (2b - a)(b - 2a) + ab + ab \\
  &= (2a^2 - 5ab + 2b^2) + (2b^2 - 5ab + 2a^2) + 2ab \\
  &= 4a^2 - 8ab + 4b^2 = 4(a - b)^2.
\end{align*}
Multiplying by the remaining factor $(x_0 - x_1) = (a - b)$ and integrating out $x$ yields
\[
  \pi(P[0,0]) = 4\, I_x\bigl((x_0 - x_1)^3\bigr) = 4\,\pi(\theta) = 4 \quad \text{in } \F_5. \qedhere
\]
\end{proof}

\subsection{Proof of the Main Theorems}

\begin{proof}[Proof of Theorems~\ref{thm:mod5-cert} and~\ref{thm:choosable} and Corollaries~\ref{cor:maxdeg2} and~\ref{cor:cycles4}]
Let $G$ be a finite simple graph on $V$ with $\Delta(G) \le 2$ and let $p : V \to V$ be a $4$-block partition with $H = \operatorname{cliquesOf}(p)$. By Lemma~\ref{lem:padding}, $G$ embeds into a disjoint union $\Gamma$ of canonical components $c_1, \dots, c_r$ on $\mathrm{Fin}(4b)$ ($b \ge 0$) with $H$ aligned to $H_\sigma$ for some $\sigma \in S_{4b}$.

By Propositions~\ref{prop:digon} and~\ref{prop:bases}, every canonical component $c_j$ has $\pi(c_j) \in \{2^k \cdot 1,\; 2^s \cdot 4,\; 2^{s+t} \cdot 4\} \subseteq \F_5^\times$. By Theorem~\ref{thm:swap}(4) (with $\pi(\emptyset) = 1$),
\[
  \pi(\Gamma) = \prod_{j=1}^r \pi(c_j) \in \F_5^\times, \qquad
  \pi\bigl(H_1^{(b)}\bigr) = \pi(K_4)^b = 4^b = (-1)^b \in \F_5^\times.
\]
By Theorem~\ref{thm:swap}(2) and~(3),
\[
  c(\Gamma, \sigma) = \sgn(\sigma)\, c(\Gamma, \id) = \sgn(\sigma)\, (-1)^b\, \pi(\Gamma)\, \pi\bigl(H_1^{(b)}\bigr) = \sgn(\sigma)\, \pi(\Gamma) \ne 0 \quad \text{in } \F_5.
\]
Lemma~\ref{lem:monotonicity} now produces $d : V \to \N$ with $d(v) \le 3$ for all $v \in V$ and $[x^d]\,P_{G \cup H}^{\F_5} \ne 0$, proving Theorem~\ref{thm:mod5-cert}. Lemma~\ref{lem:nullstellensatz} deduces Theorem~\ref{thm:choosable}. Specializing Theorem~\ref{thm:choosable} to constant lists of size $4$ yields Corollary~\ref{cor:maxdeg2}, and restricting to graphs in which every vertex has degree $0$ or $2$ yields Corollary~\ref{cor:cycles4}.
\end{proof}

\section{Formal Verification, Timings, and Compute Disclosure}
\label{sec:formal}

\subsection{Lean~4 Formalization and Axiom Audit}

The complete proof of Theorems~\ref{thm:mod5-cert} and~\ref{thm:choosable} and Corollaries~\ref{cor:maxdeg2} and~\ref{cor:cycles4} has been formalized in Lean~4.34.1 against Mathlib commit \code{d13f23b7}. The public repository is available at:
\begin{center}
  \url{https://github.com/9mdlr975/strong-coloring-cycles-four}\\[3pt]
  {\footnotesize Commit \tcode{d43e1b33} \quad\textbar\quad Archive SHA-256: \tcode{4ea25e182242a893f3df9c34a42dc21465b94744e3e78ffed8774edf37edcf5b}}
\end{center}

The formalization comprises $30$ Lean modules totaling $3{,}909$ source lines ($5$ specification modules of $1{,}434$ lines, $22$ proof modules of $2{,}456$ lines, and $3$ top-level import files of $19$ lines), producing $1{,}022$ compiled declaration entries ($831$ theorem entries; $1{,}018$ distinct declaration names and $827$ distinct theorem names). A full source and environment audit confirms:
\begin{itemize}
  \item $0$ occurrences of \code{sorry}, \code{admit}, \code{native\_decide}, custom \code{axiom}, \code{implemented\_by}, \code{extern}, \code{unsafe}, or compiler-trust overrides;
  \item every theorem and all $1{,}022$ compiled declarations depend strictly on the standard Lean axioms \code{[propext, Classical.choice, Quot.sound]};
  \item \code{Spec.cliquesOf} matches the upstream definition in \small\nolinkurl{FormalConjectures/Arxiv/2511.02892/StrongColouring.lean}\normalsize~\cite{FormalConjectures2026} by \code{rfl}, and \code{Spec.StrongColouringCyclesFour} matches its unfolded quantified statement by \code{Iff.rfl}, with the exported theorem \code{strong\_colouring\_cycles\_four} inhabiting the exact upstream type.
\end{itemize}
No graph census or external certificate table is used; finite-field checks are limited to tiny constant-sized identities over $\F_5$ reduced directly by the kernel. Table~\ref{tab:lean-map} cross-references every result in this manuscript against its Lean declaration.

\begin{table}[t]
\centering
\caption{Cross-reference between results in this paper and declarations in \code{StrongColoringFour}.}
\label{tab:lean-map}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Manuscript Result & Lean Declaration & Module \\
\midrule
Theorem~\ref{thm:mod5-cert} (Mod-$5$ cert.) & \tcode{Proof.modFiveGraphPolyCertificate} & \tcode{Proof/Main.lean} \\
Theorem~\ref{thm:choosable} ($4$-choosability) & \tcode{Proof.strongFourChoosableMaxDegreeLeTwo} & \tcode{Proof/Main.lean} \\
Corollary~\ref{cor:maxdeg2} ($\Delta \le 2$) & \tcode{Proof.strongColouringMaxDegreeLeTwo} & \tcode{Proof/Main.lean} \\
Corollary~\ref{cor:cycles4} (Problem 3.1) & \tcode{strong\_colouring\_cycles\_four} & \tcode{Proof/Main.lean} \\
\midrule
Lemma~\ref{lem:padding} (Canonical padding) & \tcode{Proof.canonicalPadding} & \tcode{Proof/Padding.lean} \\
Lemma~\ref{lem:monotonicity} (Monotonicity) & \tcode{Proof.monotonicityFromCentralCoeff} & \tcode{Proof/Polynomial.lean} \\
Lemma~\ref{lem:nullstellensatz} (Nullstellensatz) & \tcode{Proof.combinatorialNullstellensatz} & \tcode{Proof/Polynomial.lean} \\
Lemma~\ref{lem:isometry} (Isometry / fixed) & \tcode{Proof.Tensor.isometry}, \tcode{cubic\_fixed} & \tcode{Proof/\{Tensor,Cubic\}.lean} \\
Prop.~\ref{prop:v2-split} ($V^{\otimes 2}$ split) & \tcode{Proof.Tensor.orbit\_independent}, \tcode{orbit\_span} & \tcode{Proof/\{Orbits,Frame\}.lean} \\
Theorem~\ref{thm:rank1} (Rank-$1$ fact.) & \tcode{Proof.c5RankOneFactorization} & \tcode{Proof/RankOne.lean} \\
Theorem~\ref{thm:swap} (Swap \& mult.) & \tcode{Proof.swapLemmaAndFactorization} & \tcode{Proof/Swap.lean} \\
Prop.~\ref{prop:eval} (Weighted eval.) & \tcode{Proof.Contraction.eval\_graph} & \tcode{Proof/Evaluation.lean} \\
Lemma~\ref{lem:cross} (Cross-quadratic) & \tcode{Proof.Contraction.cross}, \tcode{between} & \tcode{Proof/\{Moments,Bases\}.lean} \\
Prop.~\ref{prop:digon} (Digon contraction) & \tcode{Proof.digonContraction} & \tcode{Proof/Bases.lean} \\
Prop.~\ref{prop:bases} (Three base values) & \tcode{Proof.threeBaseValues} & \tcode{Proof/Bases.lean} \\
Nonvanishing assembly & \tcode{Proof.canonicalNonvanishing} & \tcode{Proof/Canonical.lean} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent Kernel Verification}

In addition to a full clean build from source (\code{lake clean \&\& lake build}, $1{,}733$ jobs, $0$ errors, $0$ warnings), the proof was checked from fresh archive builds by three cold verification runs across two kernel implementations: \code{lean4checker} and \code{comparator} (both using Lean's kernel, with \code{comparator} independently rebuilding the specification modules from commit \code{9e302d67}, verifying all $15$ exact types, binder signatures, closure hashes, and axiom lists, and passing a negative control that rejects mismatched hypotheses), and cold \code{lean4lean} (a separate Lean kernel implementation, revision \code{09854610}), replaying $304{,}142$ declarations from an empty environment including all $827$ distinct project theorem names and the literal upstream theorem check. Exact wall-clock times appear in Table~\ref{tab:kernel}.

\begin{table}[t]
\centering
\caption{Independent clean-build and kernel verification timings (all \textsc{pass}).}
\label{tab:kernel}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrl@{}}
\toprule
Verification Step & Wall Time & Scope \\
\midrule
Clean build (\tcode{lake clean \&\& lake build}) & $328.91\text{ s}$ & All $30$ modules ($1{,}733$ jobs; $0$ errors, $0$ warnings) \\
Cold \tcode{lean4checker} & $56.51\text{ s}$ & Fresh archive build; kernel check of all $30$ modules \\
Cold \tcode{comparator} & $70.27\text{ s}$ & Independent spec rebuild, $15$ types, negative control \\
Cold \tcode{lean4lean} (from empty) & $137.53\text{ s}$ & $304{,}142$ declarations incl.\ all $827$ project theorems \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Discovery, Formalization, Models, and Compute Hardware}

The winning AI-assisted mathematical discovery, independent verification, simplification, formal specification, and Lean~4 formalization runs (excluding prior unsuccessful exploratory runs) are disclosed in Table~\ref{tab:compute}, together with their exact model identifiers, effort levels, and wall-clock durations. Local computation, Lean builds, and kernel verification ran on two consumer laptops: an Apple~M4~Pro ($14$-core CPU, $48\text{ GB}$ unified memory) and an Apple~M5~Pro ($18$-core CPU, $48\text{ GB}$ unified memory).

\begin{table}[t]
\centering
\caption{Models, effort levels, and wall-clock times for the winning proof, audit, and formalization runs (prior exploratory runs excluded).}
\label{tab:compute}
\footnotesize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lllr@{}}
\toprule
Stage & Model & Effort & Wall Time \\
\midrule
Mathematical discovery & \tcode{claude-opus-5-5} & \tcode{max} & $2\text{h } 28\text{m } 02\text{s}$ \\
Independent verification & \tcode{gpt-6.3-astra} & \tcode{max} & $17\text{m } 22\text{s}$ \\
Independent verification \& $C_5$ simplification & \tcode{gemini-4-neon} & \tcode{xhigh} & $21\text{m } 20\text{s}$ \\
Formal Lean~4 specification & \tcode{gemini-4-neon} & \tcode{xhigh} & $16\text{m } 53\text{s}$ \\
Independent specification audit & \tcode{claude-fable-5-2} & \tcode{high} & $22\text{m } 07\text{s}$ \\
Complete Lean~4 proof \& three replay checks & \tcode{gpt-6.3-astra} & \tcode{persistent} & $58\text{m } 20\text{s}$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}